\documentclass[11pt]{article}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\author{Akram Younso\\ \small Project director and contact person, Aky-lab\\
\small\href{mailto:AkramYounso@protonmail.com}{\texttt{AkramYounso@protonmail.com}}}
\date{12 December 2026}
\title{A forced signed modular extension at a prescribed leaf parent}
\begin{document}\maketitle
\begin{abstract}
Fix a graceful labeling of a tree and prescribe the parent of one new
leaf. After shifting the old ranks up one, a unique assignment of signs
up to simultaneous negation gives every unsigned modular edge length
once, with the leaf at zero. The switched edges are read from one
increasing path. At prime modulus we characterize exactly when an affine
change followed by taking absolute residues gives an ordinary graceful
labeling, and exhibit a prescribed parent for which every donor order
fails this final test. We also give a coset and sign test for arbitrary odd moduli.
\end{abstract}

\section{A leaf extension with prescribed absolute ranks}
An ordinary graceful labeling on $m$ edges uses vertex labels
$0,\ldots,m$ and edge differences $1,\ldots,m$, each once.
Write $N=2m+1$ and $[r]=\min(r\bmod N,(-r)\bmod N)$.
A $\rho$-labeling in the sense of Rosa uses distinct residues modulo
$N$ and realizes each length $[r]=1,\ldots,m$ once \cite{rosa}.
Our extension prescribes the absolute residue at every vertex. In
particular its image contains zero and one of each pair $\{i,-i\}$.
We call such an image a signed transversal.

\begin{theorem}
Let $H$ be a tree with a graceful labeling $f$ onto $0,\ldots,m-1$,
$m\ge1$. Attach a new leaf $z$ to any vertex $p$. Assign $z$ residue
zero and each old vertex $v$ residue $\epsilon_v(f(v)+1)$ modulo $N$.
Exactly two sign assignments give a $\rho$-labeling, and they are
simultaneous negatives.
\end{theorem}
\begin{proof}
Let $x<y$ be the shifted ranks of the unique old edge of length $d$.
Equal signs keep $d$; opposite signs give
\[
 A(d)=[x+y]=d+\min(2x,N-2y)>d.
\]
Draw the arcs $d\to A(d)$ on $1,\ldots,m$. Every $d<m$ has one
successor, so every path ends at $m$. The new edge supplies $q=f(p)+1$.
Switch the endpoint sign relation precisely on the path $q\to m$:
the first switch frees $q$, each later switch frees the length just
introduced, and the last supplies $m$. The empty path suffices for
$q=m$. Uniqueness follows by comparing with any other choice: at the
least length whose switch differs, all incoming switches and the new
edge agree, so its final multiplicity cannot agree. Since $H$ is a
tree, specifying all endpoint sign relations determines all vertex signs
once the sign at one vertex is chosen. The absolute residues ensure
injectivity independently of the switches.
\end{proof}

For example take the path with ranks $(0,2,1)$ and attach the new leaf
to the vertex of rank zero. The shifted path is $(1,3,2)$ modulo seven.
Here $1\to2\to3$ switches both old edges, giving the signed path
$(1,-3,2)$. Its lengths are $3,2$, and the new leaf supplies $1$.

\section{Returning to ordinary differences}
Write $S=\{0\}\cup A$ for the constructed image. By a rectification we
mean that, for some unit $u$ and center $c$ modulo $N$, replacing every
residue $x$ by $[u(x-c)]$ gives an ordinary graceful labeling of the
same tree.

\begin{theorem}
At prime $N$, rectification is possible exactly when
$A=a\{1,\ldots,m\}$ for a nonzero residue $a$. Equivalently, the
sumset $A+A$ omits a nonzero residue. Its only possible nonzero
omission is $a=(\sum_{x\in A}x)/(m(m+1)/2)$ in the prime field.
\end{theorem}
\begin{proof}
First take $c=0$. Multiplication by $u$ permutes the modular lengths.
Folding can only shorten an edge, by the triangle inequality for
distance from zero on the residue cycle. For endpoints on opposite
sides with positive radii $x<y$, strict shortening follows from
$[x+y]>y-x$. Ordinary gracefulness would preserve the total length
$m(m+1)/2$, so no old edge can shorten. Connectedness of $H$ forces
all its vertices to lie on one side. Thus $A$ is a dilation of
$\{1,\ldots,m\}$. Conversely, undoing such a dilation puts every
vertex in $[0,m]$ and preserves the full palette.

For $c\ne0$, injectivity requires $S$ to contain $c$ and one point
from each nontrivial pair under $x\mapsto 2c-x$. It already has the
same property for $x\mapsto-x$. The union of the two sets of pairs is
the path with successive vertices
$0,2c,-2c,4c,-4c,\ldots,2mc,-2mc=c$:
they are distinct since $N$ is prime. Membership alternates on the
path, starting with zero selected. Hence
$S=\{-2ci:0\le i\le m\}$, again a dilated interval.

If $a\ne0$ is omitted by $A+A$, every $x\in A$ has $a-x\notin A$.
The transversal property gives $x-a\in A\cup\{0\}$. In the cyclic
order $0,a,2a,\ldots$, every selected point thus requires all its
predecessors back to zero. Cardinality forces the first $m$ nonzero
points. Conversely their pair sums have indices from $2$ to $2m$,
omitting index one. Summing the progression gives the candidate $a$;
the denominator is nonzero modulo $2m+1$.
\end{proof}

\begin{corollary}
At prime modulus, if one may choose the graceful order of $H$, a
rectifiable extension exists precisely when $p$ can receive an extreme
rank in a graceful order of $H$.
\end{corollary}
\begin{proof}
Inverse dilation yields an ordinary graceful labeling with $z$ at zero.
Only its neighbor can supply length $m$, so $p$ has rank $m$.
Delete $z$ and subtract one. Conversely, complement an extreme-parent
order to put $p$ at $m-1$ if needed; then $q=m$ and no switch occurs.
\end{proof}

For a concrete failure take the six-vertex tree with edges
$01,02,13,24,25$ and prescribe vertex 0 as parent. The rank row
$(1,3,5,4,0,2)$ is graceful. Suppose by complementation that the
prescribed vertex has extreme rank 5. Its neighbor of rank zero must
supply length 5. Let $b$ be the rank of its other neighbor and $Y$ the
ranks of that neighbor's private leaves. Canceling the lengths used
at zero gives a bijection $x\mapsto |x-b|$ from $Y\cup\{5\}$ to
$Y\cup\{b\}$. The orbit of 5 must end at $b$ by injectivity. Above
$b$ it subtracts $b$, and below $b$ it stays below $b$. Thus $b$
divides 5 and $0<b<5$ gives $b=1$. The orbit requires three private
leaves ranked $4,3,2$, whereas neither neighbor has three. The modular
extension therefore exists for every donor labeling at modulus 13,
and none rectifies by the operations above.

The construction starts from an ordinary graceful donor. Iteration on
general modular donors would require another extension theorem.
\section{A test at composite moduli}
There is also a test for a specified nonzero center $c$ at any odd $N$.
Let $K=\langle c\rangle$ have order $2r+1$. The folded assignment is
injective for a unit $u$ exactly when
\[
 S\cap K=\{-2ic:0\le i\le r\},
\]
and, for each pair of opposite nonzero cosets of $K$, the set $S$
contains one whole coset and none of the other. Indeed the two
reflections give the preceding alternating path on $K$. Off $K$ their
composition translates by $2c$, which generates $K$. Membership must be
constant along each such orbit and opposite on the reflected orbit.
Conversely these rules select the fixed point $c$ and one point from
each two-element orbit of reflection about $c$, proving injectivity.

Under these conditions remove the vertex of residue $c$ from the
extended tree. For a fixed unit $u$, ordinary gracefulness holds exactly
when the representatives of $u(x-c)$ in $[-m,m]$ have constant sign
within each remaining component. Indeed edges at the center retain
their lengths, and every other edge shortens strictly on folding
exactly when its endpoints have opposite signs. The length sum forbids
even one shortening. Conversely without shortening the modular spectrum
is unchanged. Together with the zero-center dilation test this gives a
finite criterion for all odd moduli without a primality assumption.

\paragraph{Project and research support.}
Akram Younso directed the project and serves as contact. AI agents developed the arguments and verification code. Codex prepared and checked the manuscript. We welcome support from AI laboratories for model access and computing time to extend the proofs and their formal verification.

\smallskip\noindent{\small Manuscript and TeX source licensed under \href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.}\end{document}